\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=black,urlcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\cH}{\mathcal H}
\newcommand{\cW}{\mathcal W}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\HH}{\dim_{\mathrm H}}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\author{Tuomas Peronvuo}
\date{2 January 2027}

\title{Which smooth maps preserve\\continued-fraction normality?}
\hypersetup{pdftitle={Which smooth maps preserve continued-fraction normality?}}
\begin{document}
\maketitle
\begin{abstract}
We propose two classifications for regular continued fractions. A $C^3$ interval diffeomorphism preserves normality at every normal input exactly when it is rational fractional-linear. At any fixed finite order of word frequencies the preserving group shrinks to the integral unimodular group. Each failure occurs on a set of full Hausdorff dimension. In particular a single simply normal input can have divergent digit-one frequency after every nonunimodular rational projective change. For full normality we construct a nonlinear $C^{2,1}$ preserving diffeomorphism, showing the role of the third derivative. The main dynamical result is joint geodesic equidistribution for smooth images of the natural Hausdorff measures of bounded continued-fraction sets, including arbitrary irrational translates. We use a projective approximation of the image maps, a regenerative decomposition, and stationary measure rigidity.
\end{abstract}

\section{Two different preserving groups}

Write $x=[a_0;a_1,a_2,\ldots]$ for an irrational and $[w]$ for a continued-fraction cylinder in $(0,1)$ after the integer part. Write $\gamma$ for Gauss measure $dx/((1+x)\log 2)$, with natural logarithms throughout. For $r\ge1$ let $\mathcal N_r$ consist of irrationals with the correct limiting frequencies $\gamma([w])$ at all sliding words $w$ of lengths at most $r$. Write $\mathcal N_\infty=\bigcap_r\mathcal N_r$. In particular $\mathcal N_1$ is simple continued-fraction normality. The integer part is immaterial. We write $\PGL_2(\Z)$ for the projective action of matrices of determinant $\pm1$ with integer entries.

\begin{thm}[Classification]\label{class}
Let $f$ be a $C^3$ diffeomorphism on a nonempty open real interval $I$ onto its image. For $r\in\N\cup\{\infty\}$,
\[
 f(I\cap\mathcal N_r)\subset\mathcal N_r
 \quad\Longleftrightarrow\quad
 f\text{ is the restriction of an element of }
 \begin{cases}
 \PGL_2(\Z), &r<\infty,\\
 \PGL_2(\Q), &r=\infty .
 \end{cases}
\]
If the condition on the right fails on an open subinterval $J$, then the set of counterexamples in $J$ has Hausdorff dimension one, even requiring irrational output. For $r=\infty$ the counterexamples can have bounded output digits, with bounds allowed to vary.
\end{thm}

\begin{thm}[Simultaneous failure at finite order]\label{sim}
For each fixed finite $r$, in every open interval there is a set of Hausdorff dimension one contained in $\mathcal N_r$ such that, for every point $x$ of the set and \emph{every} $A\in\PGL_2(\Q)\setminus\PGL_2(\Z)$, the digit-one frequency of $Ax$ fails to converge.
\end{thm}

\begin{thm}[Regularity boundary]\label{boundary}
There is an increasing diffeomorphism of $\R$, equal to the identity off $[0,1]$, with both it and its inverse of class $C^{2,1}$, which preserves $\mathcal N_\infty$ and is not fractional-linear. Here $C^{2,1}$ means that the second derivative is Lipschitz.
\end{thm}

The positive full-normality implication in Theorem~\ref{class} is Vandehey's theorem \cite[Theorem 1.1]{Van}. His Section 7 also asks about quadratic irrational coefficients and, following Mend\`es France, about rational multiplication and addition for simple normality. Theorem~\ref{sim} answers the latter question in the negative already for $x\mapsto 2x$ and $x\mapsto x+1/2$. For the former question, the negative result for irrational fractional-linear maps is obtainable from Simmons and Weiss \cite[Theorems 9.6 and 13.1]{SW} applied to conjugated Bernoulli systems. We give details of the arithmetic criterion below. We make no priority claim for that special case.

For instance the set of $x\in(0,1)$ which are normal for continued fractions and for which $x^2$ has bounded partial quotients has Hausdorff dimension one. In the opposite direction, with respect to the natural measure on numbers with digits $1$ and $2$, almost every $x$ has $x^2,x^3,\ldots$ all normal. These examples follow from the same dynamical statement.

\subsection{The dynamical theorem}

Let $T_b=\left(\begin{smallmatrix}0&1\\1&b\end{smallmatrix}\right)$ act by $t\mapsto 1/(b+t)$, and put $P(w)=\prod_i T_{w_i}$ in written order. Let $\cW$ contain at least two distinct words, all of the same positive even length, over finitely many positive digits. Put
\[
 K=\{[0;w_1w_2\cdots]:w_i\in\cW\},\quad
 \delta=\HH K,\quad \nu=\cH^\delta|_K/\cH^\delta(K).
\]
We also allow $\nu$ to be any full-support Bernoulli distribution on these words. Let $G=\SL_2(\R)$, $\Gamma=\SL_2(\Z)$, $X=G/\Gamma$, with invariant probability $m_X$. Use
\[
 U_z=\begin{pmatrix}1&z\\0&1\end{pmatrix},\quad
 L_z=\begin{pmatrix}1&0\\z&1\end{pmatrix},\quad
 a_t=\diag(e^t,e^{-t}),\quad b_y=U_{-y}\Gamma .
\]
For a $C^3$ function $f$ with positive derivative define
\begin{equation}\label{H}
 H_f(x)=U_x\diag(f'(x)^{-1/2},f'(x)^{1/2})
          L_{f''(x)/(2f'(x)^2)}U_{-f(x)}.
\end{equation}
This projective map takes $f(x)$ to $x$ and agrees to second order there with $f^{-1}$. A decreasing function can be reflected in the output. This preserves normality by the elementary tail identities, and is a fixed automorphism on the lattice space.

\begin{thm}[Smooth images of continued-fraction sets]\label{flow}
Let $f_1,\ldots,f_d$ be increasing $C^3$ diffeomorphisms on an open interval containing $K$. Write $H_i=H_{f_i}$ and $H_0=I$. Suppose that for $\nu$-almost every $x$ and every $0\le i<j\le d$,
\begin{equation}\label{irr}
                 H_i(x)^{-1}H_j(x)\notin\PGL_2(\Q)
\end{equation}
in the projective sense. Then for $\nu$-almost every $x$
\begin{equation}\label{floweq}
  \frac1T\int_0^T \delta_{(a_t b_{f_1(x)},\ldots,a_t b_{f_d(x)})}\dd t
                \ \longrightarrow\ m_X^{\otimes d}
\end{equation}
weakly. In particular every $f_i(x)$ is continued-fraction normal.

For real analytic $f_i$, condition \eqref{irr} follows if none of $f_0(x)=x,f_1,\ldots,f_d$ is a rational projective transform of another. In that case, as a consequence we obtain exponential deviations for the total variation of every fixed-length digit law and for the logarithmic denominator exponent (Corollary~\ref{digital}). More precisely, for any fixed bounded continuous test in \eqref{floweq} and fixed positive tolerance, the probability of a deviation exceeding this tolerance is $O(e^{-cT})$ for some $c>0$.
\end{thm}

The simultaneous conclusion uses one common geodesic time. It does not assert independence at equal continued-fraction digit indices. In the analytic case a rational coincidence of the matrices implies $f_i(x)=Q f_j(x)$ for some fixed rational projective $Q$ at that point. Unless the relation is identical, the possible points form a null set by analyticity and countability. Cross multiplication avoids any issue at poles.

\begin{cor}\label{translate}
For $M\ge2$ let $F_M$ be the set with all digits in $[1,M]$ after the zero integer part. For every fixed irrational $\alpha$, almost every point of $F_M+\alpha$ in its Hausdorff dimension is continued-fraction normal. For any countable list of shifts irrational and pairwise distinct modulo $\Q$, the corresponding geodesic paths are jointly generic in every finite sublist for the same almost every starting point in $F_M$.
\end{cor}
\begin{proof}
Use all two-digit words, translations in \eqref{H}, and a countable intersection. The exceptional set can depend on the list.
\end{proof}

Simmons and Weiss explicitly distinguish Hausdorff measure from Bernoulli measures for these translations in \cite[Example 9.2]{SW}. The online argument \cite{Davis} proves the almost-everywhere failure of bad approximability and distinguishes that assertion from Gauss normality. The proof here addresses the latter. The regenerative step below follows the complete-connections approach of Comets, Fern\'andez and Ferrari \cite{CFF}. The stationary classification we use is that of Prohaska, Sert and Shi \cite{PSS}. In the different setting of positional normality, Manai \cite{Manai} gives a smooth rigidity theorem and a construction at the Lipschitz boundary. Section~\ref{sec:boundary} adapts the idea of rationalizing the gaps of a compact normal set using a matrix differential equation.

\section{Regeneration of the natural measure}\label{reg}

Write $P(w)=\left(\begin{smallmatrix}p_-&p\\q_-&q\end{smallmatrix}\right)$ for a nonempty concatenation. Its branch has absolute derivative $(q+q_-t)^{-2}$, with distortion at most four on $[0,1]$. Each allowed block contracts by a common factor less than one, and has derivative bounded below away from zero. The compact pieces $P(w)K$ for $w\in\cW$ are disjoint, since they lie in distinct open cylinders.

We record why $0<\cH^\delta(K)<\infty$. Let $Z_n(s)$ be the sum over $n$ blocks of the $s$th powers of the supremum derivatives of their products. Distortion gives
$4^{-s}Z_n Z_l\le Z_{n+l}\le Z_n Z_l$. The limit of $n^{-1}\log Z_n(s)$ decreases continuously from $\log|\cW|$ to negative values by the uniform upper and lower contraction bounds. At its zero $s$ we have $1\le Z_n(s)\le4^s$ by taking multiples. Covers give a finite upper bound for the $s$-measure. Weak limits of the normalized weights at deep levels give each cylinder mass at most a constant times its diameter to the power $s$, by the same product inequalities. Stop each branch when its interval first has length below a given radius. The lengths are comparable to the radius and the intervals have disjoint interiors. The resulting ball bound gives positive $s$-measure and $s=\delta$. We shall use
\begin{equation}\label{frost}
           \nu(B(z,r))\le C r^\kappa\qquad (0<r<1)
\end{equation}
for some $\kappa>0$. This also holds for Bernoulli weights by the same stopping argument, since cylinder probabilities decay exponentially and the contraction has a positive lower bound.

\begin{lem}[Independent strings]\label{renew}
Under either source the digit sequence can be generated by an initial finite string of allowed blocks followed by independent identically distributed nonempty strings of allowed blocks. The future strings are independent of the initial string. Their lengths and the initial length have exponential tails. Every one-block string occurs with positive probability among the independent strings.
\end{lem}
\begin{proof}
The Bernoulli case is immediate. Under the Hausdorff law the next-block probabilities after prefix $P$ are
\[
 p(w\mid P)=
 \frac{\int_{P(w)K}(1+\beta t)^{-2\delta}\dd\nu(t)}
      {\int_K(1+\beta t)^{-2\delta}\dd\nu(t)},\qquad
 \beta=q_-/q,
\]
with $\beta=0$ initially. Indeed a differentiable injective branch transforms Hausdorff measure by the $\delta$th power of its absolute derivative, by subdivision and the two Lipschitz bounds on each piece. The probabilities are uniformly positive and Lipschitz in $\beta$. The backward ratio is obtained by appending digits via $\beta\mapsto 1/(b+\beta)$. Therefore histories sharing the last $j$ blocks have probabilities differing by $O(\theta^j)$, for some $\theta<1$. Include finite histories by padding to the left with a start symbol.

Here are details of the independent-string representation. For a suffix $v$ of length $j$ let $l_j(w,v)$ be the infimum of the next probabilities among histories ending in $v$, and $s_j=\inf_v\sum_w l_j(w,v)$. Thus $s_0>0$, $s_j$ increases to one and $1-s_j=O(\theta^j)$. Choose subprobabilities $p_j(w,v)\le l_j(w,v)$ with total $s_j$, each extending the preceding subprobability entrywise on the shorter suffix. This is feasible because the upper bounds increase. Put $s_{-1}=0$, $p_{-1}=0$. At each time $i\ge0$ draw an independent uniform mark $u_i$ in $[0,1)$. If $s_{j-1}\le u_i<s_j$, use the last $j$ blocks to split this interval according to the increments $p_j-p_{j-1}$. Thus the choice has the correct probabilities and the required lookback $D_i=j$ depends only on the current mark.

A cut at $i$ is the event $A_i=\{D_{i+t}\le t\ \forall t\ge0\}$, of probability $p_*=\prod_{t\ge0}s_t>0$. There are infinitely many cuts almost surely by the ergodic theorem on the marks. Conditional on $A_i$, decisions after this cut use no earlier symbols. Moreover on $A_j$ for $j>i$, each event $A_l$ for $i\le l<j$ is decided by marks from $l$ through $j-1$. Thus the event that the next cut is $j$, together with all marks preceding it and the starting cut condition, factors into a condition on those preceding marks and $A_j$. The same factorization holds at the first cut. Iteration proves independence and identical laws for the complete strings. A single block $w$ has positive probability by taking the mark for $w$ at lookback zero and a cut at the following time.

For clarity, let $f_n$ be the gap law given a cut at zero. Then $u_n^*=\Pr(A_n\mid A_0)=\prod_{j<n}s_j$ tends to $p_*$ exponentially. The renewal identity gives
\[
 \sum_{n\ge1} f_n z^n =1-\Big(\sum_{n\ge0} u_n^*z^n\Big)^{-1}.
\]
The right side extends analytically across $1$ since the series being inverted has a simple pole. For nonnegative coefficients this implies an exponential moment. Indeed all left derivatives at one give the factorial moments by monotone convergence, and the Taylor series at one evaluated a little to the right sums the desired moment by positivity. By stationarity of cut indicators the probability the first cut is at $n$ equals the difference between the probabilities of no cuts for $n$ and $n+1$ successive times. Subtracting at the other end gives $p_*\sum_{j>n} f_j$. This proves the remaining tail bound.
\end{proof}

\section{An initial lattice depending on the entire future}

Let $P_n$ be the digit matrix of the initial string of Lemma~\ref{renew} and the next $n$ independent strings. Write $q_n$ for its lower right entry, with $P_0=I$ if the initial string is empty. The letters of the independent process will be denoted $W_1,W_2,\ldots$, each a string of allowed blocks. Define
\[
 Z_n=(P_n^{-1}H_i(x)\Gamma)_{1\le i\le d}\in X^d,\qquad
 Z_{n,0}=\Gamma,\qquad \mu=\mathcal L(P(W_1)^{-1}).
\]
Thus $Z_{n+1}=P(W_{n+1})^{-1}Z_n$ exactly, by diagonal left action. The starting state depends on all the increments. We will replace the current state by one measurable from the observed past for the purpose of testing each new increment.

\begin{lem}[Projective approximation]\label{jet}
If $y$ and $x$ belong to the same prefix cylinder with even product $P$, denominator $q$, then
\[
       P^{-1}H_f(y)H_f(x)^{-1}P=I+O(q^{-4}).
\]
This holds uniformly for all sufficiently deep prefixes meeting $K$, with both points in the indicated domain near $K$.
\end{lem}
\begin{proof}
Put $E=\left(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\right)$ and $Sf=f'''/f'-\tfrac32(f''/f')^2$. Direct differentiation of \eqref{H} gives
\[
 H_f'(z)H_f(z)^{-1}=\tfrac12 Sf(z)\,U_z E U_{-z}.
\]
For $z=P\cdot u$ the identity
\[
 P^{-1}U_z E U_{-z}P=(q+q_-u)^{-2}U_u E U_{-u}
\]
follows by multiplication. Thus the left logarithmic derivative of the conjugated path is $O(q^{-2})$ on an interval of length at most $q^{-2}$. Integrating the matrix equation gives the bound.
\end{proof}

Denote by $\widehat Z_n$ the adapted state obtained by evaluating $H_i$ at a fixed extension in $K$ of the observed prefix. Each coordinate differs from the true state by a left multiplier $I+O(q_n^{-4})$. We next give tests for which even a logarithmic singularity on a rational relation is compatible with this estimate.

\subsection{Separation from rational relations}

For each projectively rational positive-determinant matrix choose a representative $Q\in G$. For $g\Gamma,h\Gamma\in X$ define
\[
 d_Q(g\Gamma,h\Gamma)=\min\left(1,\inf_{B\in\Gamma Q\Gamma}
                 \|gBh^{-1}-I\|_{\rm F}\right)
\]
using Frobenius norm. The double coset is discrete since it is contained in a fixed scalar multiple of the integral matrices. On relatively compact lift charts the infimum below one involves only finitely many matrices. This gives continuity and identifies the zero set as the closed diagonal orbit through $(\Gamma,Q\Gamma)$. The definition is independent of lifts. Use this test also with the constant zeroth coordinate. In that case the orbit condition just records membership in the finite set $\Gamma Q\Gamma/\Gamma$.

Under simultaneous left multiplication by $D$ the candidate errors are conjugated by $D$. With $\chi(D)=\|D\|_{\rm op}\|D^{-1}\|_{\rm op}$ we therefore have
\begin{equation}\label{transport}
 \chi(D)^{-1}d_Q(z)\le d_Q(Dz)\le\chi(D)d_Q(z).
\end{equation}
For the zeroth coordinate this holds when $D\in\Gamma$, which suffices. For each fixed pair write $d_*(x)=d_Q(H_i(x)\Gamma,H_j(x)\Gamma)$. Then
\[
             d_Q(Z_n)\ge d_*(x)/(4q_n^2)
\]
since all entries of $P_n$ have size at most $q_n$. Independent small left multipliers of size $I+O(\rho)$ perturb $d_Q$ additively by $O(\rho)$, uniformly even at the cusp. Indeed each candidate within one of the identity is bounded, and one can argue in both directions. Thus the error in using $\widehat Z_n$ is relatively $O(q_n^{-2}/d_*(x))$ whenever this quantity is small. This is the reason for taking second-order projective contact.

For the analytic assertion, for fixed $Q$ and pair there exist positive constants $C,c$ such that
\begin{equation}\label{tail}
       \nu\{x:d_*(x)<e^{-t}\}\le Ce^{-ct}.
\end{equation}
Only finitely many matrices compete on the compact source. For each, at least one entry of the error matrix is analytic and not identically zero. Its zeros on the compact set are finite and of finite order. Use the resulting power bound for sublevel intervals and \eqref{frost}.

\subsection{Two uniform expansion estimates}

Let $D=P(W_1\cdots W_l)^{-1}$ have law $\mu^{*l}$. For a sufficiently large fixed $l$ there exists $c_0>0$ with
\begin{equation}\label{expand}
 \inf_{\|v\|=1}\E\log\|Dv\|>2c_0,\qquad
 \inf_{\|B\|_{\rm F}=1,\ \operatorname{tr} B=0}
             \E\log\|DBD^{-1}\|_{\rm F}>2c_0.
\end{equation}
Here is a direct proof. Write $p/q$ for the final convergent of the concatenation. The first coordinate of $Dv$ is $q(v_1-(p/q)v_2)$, and the upper right entry of $DBD^{-1}$ is
\[
          q^2(1,-p/q)B(p/q,1)^{\mathsf T}.
\]
Both polynomials in $p/q$ are nonzero for the indicated unit inputs. The limiting real of the independent concatenation has an atomless law. Indeed, it is the image of the original marks conditioned on a cut at zero, an event of positive probability, and the unconditioned law has \eqref{frost}. In the Bernoulli case the assertion is immediate. Uniformly in the unit inputs the small-value probabilities can be made arbitrarily small by fixing a sufficiently small positive threshold and taking $l$ large. Otherwise take a converging subsequence of unit inputs with thresholds tending to zero. Almost sure convergence of the convergents then gives positive mass on the zeros of a nonzero polynomial.

The lower bound $\log q\ge c_1 l$ follows from the minimum block length. On the exceptional set the possible negative logarithms are bounded in magnitude by a constant times the total number of digits in the $l$ strings. This sum has second moment $O(l^2)$ by Lemma~\ref{renew}. Cauchy--Schwarz and the preceding small-probability estimate prove \eqref{expand}.

\section{Stationary limits and exclusion of proper orbits}\label{station}

We prove the convergence of $N^{-1}\sum_{n<N}\delta_{Z_n}$ to $m_X^{\otimes d}$, jointly with every bounded window of past and future independent strings. We give a version of the argument that will also yield the exponential estimate.

\subsection{Testing the independent increments}

For fixed $l$ put $D_n=P(W_{n+1}\cdots W_{n+l})^{-1}$. For the tests $B(z,D)$ below we use
\begin{equation}\label{mart}
 \frac1N\sum_{n<N}\left(B(\widehat Z_n,D_n)-
              \int B(\widehat Z_n,D)\dd\mu^{*l}(D)\right)\longrightarrow0 .
\end{equation}
For bounded tests, split by residues modulo $l$. The sums are of bounded martingale differences for the filtration generated by the initial string and the strings observed so far. Azuma's inequality gives exponential tails at every fixed tolerance. This also applies if a test depends on the actual next $l$ strings, using their product probability law. Tests dominated by a constant times the sum of their lengths are allowed. First restrict to lengths with total at most $R$. By the exponential moment and the exponential Markov inequality on disjoint windows, the average contribution of the complementary tails exceeds any fixed tolerance with exponentially small probability for $R$ sufficiently large. The same argument applies to conditional means. We use countably many tests, including countable dense families of compactly supported continuous functions on the product and on each separate coordinate (together with constants), fixed cylinder indicators of strings, and the drift tests below.

One can replace $\widehat Z_n$ by $Z_n$ in \eqref{mart} for bounded continuous compactly supported tests of the present or next state. For bounded lengths this is uniform by Lemma~\ref{jet} and uniform continuity under small left translations. For the drift tests we justify the replacement separately. In particular any tight limit is stationary for $\mu$ by taking $l=1$ and telescoping. Stationarity here and below means equality of a probability with the average of its left translates by the stated law.

\subsection{No loss of mass at the cusp}

Consider one coordinate. Let $\lambda_1$ denote the Euclidean shortest-vector length and put $F(z)=\log\min(1,\lambda_1(z))$. The increments under $D$ have magnitude at most $\log\chi(D)$ and are stable under the small multipliers of Lemma~\ref{jet} after restricting to bounded lengths. Define $\psi(z)=\E_D(F(Dz)-F(z))$ for the fixed $l$ in \eqref{expand}. This is bounded and continuous. Near the cusp its lower limit is at least $2c_0$. Indeed on any sequence escaping compact sets the shortest length tends to zero by Mahler compactness. After a subsequence the shortest unit directions converge. For each fixed $D$ the shortest vector remains the shortest after applying $D$ sufficiently far along the sequence, by the determinant bound for independent vectors. Dominated convergence and \eqref{expand} give the assertion.

Every probability limit on the one-point compactification is stationary there, since each step extends continuously fixing the cusp. Extend $\psi$ by $c_0$ at the cusp. By \eqref{mart} and telescoping the upper limit of its averages is at most zero, since $F\le0$. The integral of the extended lower semicontinuous function in the limit is therefore at most zero. On the interior the integral is zero by stationarity of the restricted measure, first truncating $F$ from below and then using the integrable increment bound. Hence there is no cusp mass. Applying this to each coordinate proves tightness on the product.

\subsection{No mass on any rational relation}

Fix a pair and $Q$, let $F=\log d_Q$ on the complement of the zero set, and again let $\psi(z)=\E_D(F(Dz)-F(z))$. The true trajectory avoids the zero set by \eqref{irr} and \eqref{transport}. Set the increment equal to zero there when testing the adapted states. It is bounded in absolute value by $\log\chi(D)$. For every fixed length cutoff \eqref{transport} and the relative error estimate after it give a vanishing error in \eqref{mart}, because $d_*(x)>0$ almost surely. Thus again $\limsup N^{-1}\sum_{n<N}\psi(Z_n)\le0$ by telescoping.

At any point of the zero set there is locally a single matrix realizing the vanishing error in chosen lifts. Along a sequence tending to that point from outside, write the corresponding product as $I+E$ and pass to a limit of $E/\|E\|_{\rm F}$. It is a traceless unit matrix since $\operatorname{tr} E=-\det E$. For each fixed $D$ the same candidate remains minimizing near the point after conjugation, by local finiteness. Dominated convergence and the adjoint estimate in \eqref{expand} give $\liminf\psi\ge2c_0$ there. No uniform injectivity radius on the whole orbit is needed. Extend by $c_0$ on the zero set. As at the cusp, lower semicontinuity and truncation on the invariant complement imply that the limit gives zero mass to this set. This holds simultaneously for the countably many pairs and rational matrices.

\subsection{Why only the full product remains}

The group generated by the support of $\mu$ is Zariski dense in $G$. Indeed it contains inverses of two distinct fixed-length block matrices by Lemma~\ref{renew}. The two original positive hyperbolic integral matrices have different attracting fixed points, by uniqueness of the periodic expansions. They have no common fixed point since their repelling points are the negative quadratic conjugates. For completeness, the powers of either are Zariski dense in its split torus. In an eigenbasis of the first, the Lie algebra of the second torus has nonzero components in both off-diagonal directions, otherwise they share an eigenline. Bracketing with the first diagonal generator gives all of $\mathfrak{sl}_2$.

Now use \cite[Proposition 3.1 and Theorem 1.1]{PSS} for the diagonal copy of $G$ inside $G^d$, with discrete subgroup $\Gamma^d$. The first moment is finite since the logarithmic norm is bounded by a constant times the string length. Zariski density gives expansion. Every ergodic stationary component is homogeneous, invariant under the group generated by the walk, and its stabilizer's identity component is normalized by diagonal $G$. Almost every component avoids all the preceding zero sets by nonnegativity and countability.

Let $S$ denote the stabilizer of such a component. Its Lie algebra is $\mathfrak{sl}_2\otimes V$ for a subspace $V\subset\R^d$, by irreducibility of the adjoint representation and its scalar commutant. Equivalently project onto the three weight spaces and use the raising and lowering operators. The bracket makes $V$ closed under coordinatewise multiplication. Thus on its active coordinates $V$ is exactly the functions constant on classes of a partition, and on the remaining coordinates it vanishes. To see this take a generic element separating all distinct evaluations and nonzero on the active classes, then interpolate indicator polynomials with zero constant term.

An inactive coordinate would give a countable projection of the homogeneous orbit supporting the measure, since $S$ has countably many components. A positive atom has a finite orbit under the generated group by invariance. If $g\Gamma$ has such an orbit, a finite-index subgroup conjugates by $g$ into $\Gamma$. In particular suitable positive powers of the two hyperbolic matrices above satisfy $A_i g=g B_i$ with $A_i,B_i$ integral. The simultaneous real solution space for $g$ has dimension one by the scalar common centralizer, hence admits a rational basis. This makes $g$ projectively rational, excluded by the zeroth-coordinate tests.

If two active coordinates are in the same class, the projection of $S^\circ$ to them is diagonal $G$. The projection of $S$ normalizes that diagonal, so its entries differ only by a central sign, which acts trivially. The projected measure consequently lies on a single diagonal orbit and is invariant there. Its finite mass forces the intersection of the two conjugate stabilizer lattices to have finite covolume, hence finite index in both. The relative matrix is projectively rational by the same intertwining argument applied to a finite-index subgroup of $\Gamma$. This contradicts the corresponding pair test. All coordinates are thus separate and active. We have $S^\circ=G^d$, proving the product Haar assertion.

\subsection{Windows of strings}

For a fixed finite window around $n$ start the test at its left end $n-j$. Use \eqref{mart} with an indicator of the prescribed window and a compactly supported continuous test of $Z_{n-j}$ translated by the product of the first $j$ specified inverse matrices. For the true states this tests $Z_n$. Haar invariance gives the product of the window probability and the Haar integral. End effects are negligible. Finite truncation of the countable alphabet is justified by the length bound used in \eqref{mart}. Hence the joint limit at a typical index is independent product Haar and a two-sided independent string sequence.

\section{Returning to actual time}\label{time}

Let $t_n=\log q_n$, $\beta_n=q_{n,-}/q_n$ and $u_n=P_n^{-1}\cdot x$, taking $\beta_n=0$ at the empty prefix. With $\det P_n=1$, direct multiplication gives
\[
 a_{t_n}U_{-x}P_n=
 B_n=\begin{pmatrix}
  (1+\beta_n u_n)^{-1}&-u_n/(1+\beta_n u_n)\\
  \beta_n&1
 \end{pmatrix}.
\]
The two tail coordinates are uniformly approximated by a fixed number of past and future strings as that number increases, by uniform contraction. The roof $t_{n+1}-t_n$ is
$\log(q(W_{n+1})+\beta_n p(W_{n+1}))$, using the last column of the next string matrix. It is bounded below by $\log2$, and above by a constant times the length of that string. Let $\bar\tau$ be its positive finite mean in the two-sided independent process.

Apply the joint convergence above to the integral over the interval $0\le s<t_{n+1}-t_n$ of a compactly supported continuous test at $a_s B_n Z_n$, with common left actions. Truncate the next string length first, then approximate the two tails by finite windows. The matrices used for this approximation lie in a compact set at each cutoff, and the discarded integrals have vanishing upper mean as the cutoff grows. In the limit each fixed left action preserves product Haar. Thus the average of these integrals per string tends to $\bar\tau$ times the Haar integral, and $t_N/N\to\bar\tau$. The initial interval is negligible, and interpolation to all times follows from $t_{N+1}/t_N\to1$.

The $i$th component of $a_s B_n Z_n$ equals
\[
 a_{t_n+s}U_{-x}H_i(x)\Gamma
   = \big(a_{t_n+s} C_i(x)a_{-t_n-s}\big)\,
                         a_{t_n+s} b_{f_i(x)},\qquad
 C_i(x)=U_{-x}H_i(x)U_{f_i(x)} .
\]
By \eqref{H}, $C_i(x)$ is lower triangular with positive diagonal. Its conjugate tends uniformly to the diagonal part as the time tends to infinity. Coordinatewise fixed diagonal translations preserve product Haar. This proves \eqref{floweq}. The space $G/\Gamma$ identifies with $\PGL_2(\R)/\PGL_2(\Z)$ by taking positive-determinant representatives. The sign of the unipotent parameter can be changed by conjugating by a diagonal reflection, and adding an integer does not change the coset. Thus \cite[Theorem 13.1]{SW} gives the assertion about the Gauss map.

\subsection{Exponential exceptional sets for analytic maps}

We specify the quantifiers since ordinary almost-sure convergence would not suffice here. Suppose for some fixed test and tolerance the exceptional events along $T_j\to\infty$ have probabilities $\exp(-o(T_j))$. Work on the probability space of the generating marks and put $N_j=\lfloor T_j/\bar\tau\rfloor$. We may choose a witness in each of a subsequence of these events with the following simultaneous properties.
\begin{enumerate}
\item Initial string length is $o(N_j)$, and $-\log d_*(x)=o(N_j)$ for every fixed pair and $Q$.
\item All adapted centered averages \eqref{mart} used above tend to zero. String length tails in averages are uniformly integrable along this sequence in the sense that their limiting upper means vanish as the cutoff grows.
\end{enumerate}
Indeed, every finite collection of these requirements at fixed tolerances fails with exponentially small probability by \eqref{tail}, Lemma~\ref{renew}, Azuma and the exponential Markov bound. Use an increasing list of finite requirements and a diagonal subsequence. A countable dense family of compactly supported tests suffices. For length tails one may demand for each integer cutoff that the upper bound is the expectation plus the reciprocal of the cutoff. Include each fixed finite extension of the observed index range, to cover windows meeting the final endpoint. In particular any one of the first or last finitely many lengths divided by $N_j$ tends to zero, by separating off a fixed cutoff and then letting it grow.

All empirical limit arguments still hold for these varying witnesses. In the rational-relation tests the initial logarithmic loss is $o(N_j)$ by \eqref{transport} and the initial length bound. At each index $n\ge\eps N_j$ the relative approximation error tends uniformly to zero for each fixed test, since $q_n$ grows at least exponentially in $n$. Discard the first $\eps N_j$ terms in comparing the bounded-length increments, then let $\eps$ decrease to zero and remove the length cutoff. The same initial length bound controls the initial cusp loss. Telescoping the last $l$ differences only needs the upper bound zero at the final endpoints and the $o(N_j)$ lower error at the first $l$ endpoints, the latter by uniform integrability of the lengths.

Consequently $t_{N_j}/T_j\to1$ and the time argument gives product Haar convergence along the witnesses. Take a further subsequence on which the coordinate diagonal corrections converge, using compactness of $K$. Weak convergence to a probability extends from compactly supported tests to bounded continuous tests by tightness, and time averages up to $T_j$ differ negligibly from those up to $t_{N_j}$. This contradicts the choice of exceptional events. The proof of Theorem~\ref{flow} is complete.

\subsection{Exponential estimates in digit time}

For an irrational $y$ let $\pi_{N,l}(y)$ be the empirical probability of the $N$ sliding words of length $l$ starting at positions $1,\ldots,N$, and let $\gamma_l$ be the Gauss word law. Write $q_N(y)$ for the $N$th convergent denominator.

\begin{cor}\label{digital}
In the analytic case of Theorem~\ref{flow}, for each fixed $l$ and every $\eps>0$, outside a set of $\nu$-probability at most $C e^{-cN}$, simultaneously for $i=1,\ldots,d$,
\[
 \|\pi_{N,l}(f_i(x))-\gamma_l\|_{\rm TV}<\eps,\qquad
 \left|\frac{\log q_N(f_i(x))}{N}-\frac{\pi^2}{12\log 2}\right|<\eps .
\]
The same conclusion and the exponential assertion of Theorem~\ref{flow} hold under $C^3$ regularity if each relative jet $H_i^{-1}H_j$, including $i=0$, is either a constant projectively irrational matrix or has nonvanishing derivative on $K$.
\end{cor}
\begin{proof}
The last condition implies \eqref{tail} by a finite covering with neighborhoods on which one entry has derivative bounded away from zero, and \eqref{frost}. The two matrix distances on the compact set are comparable to the minimum of the relative jet's distances to the finitely many relevant matrices, capped at one. This proves the claimed extension of the flow estimate.

Here are details of the time conversion. For a lattice vector $(p,q)$ with $q>0$ call it a record when $|p|$ is minimal at its height $q$ and strictly smaller than at all smaller positive heights. Count ties at one height once. At lattices with no axial vector the records are discrete and successive records form a basis, with opposite horizontal signs. Indeed the sign assertion follows by taking a difference. If the pair failed to generate the lattice, the centered parallelogram would give a nonzero vector with vertical magnitude less than the later height and horizontal magnitude less than the earlier error, contradicting consecutiveness. The next record is obtained by adding to the earlier vector $j$ copies of the later one, where $j$ is the integer part of the ratio of their absolute horizontal errors. The resulting pair is again a basis of increasing heights and decreasing errors with opposite signs. Such a basis gives consecutive records since combinations with opposite coefficients add horizontal magnitudes, and a nonnegative combination below the later height can only use the earlier column.

Let $F_w$ count records with $1<q\le e$ whose next $l$ updates have digits $w$, using no digit restriction for the empty word. Use the same rule for $b_y$ and its forward orbit from the first strict convergent pair on, and discard any ambiguous initial update. In fact at $b_y$ the successive record heights are precisely the distinct convergent denominators, by best approximation of the second kind. The update rule gives the successive continued-fraction digits after at most a bounded initial discrepancy. There are uniformly boundedly many records in the fixed interval, by denominator doubling every two updates or by taking differences of vectors of like horizontal sign in $(R,2R]$. For definiteness count only strict records with a preceding basis pair and all required strict updates, counting an undefined update as a failure. This gives bounded measurable functions whose discontinuities are Haar-null. To see the local assertion at a lattice with irrational row directions, fix a vector of height strictly between zero and one. It bounds the horizontal errors of all competing records in the window, also on a neighborhood. Only finitely many lattice labels can then compete. Each consecutive basis inequality and each required finite update persists locally in the absence of equalities. The excluded equalities, including the endpoints, lie in countably many proper equations on matrix entries.

Each crossing contributes exactly one unit of integration time except within one unit of an endpoint. Consequently, with $J_y(Q)=\max\{j:q_j(y)\le Q\}$ and $q_0=1$,
\[
 \int_0^T F_w(a_t b_y)\dd t
 =\sum_{j=0}^{J_y(e^T)-1}
       \one_{\{(a_{j+1}(y),\ldots,a_{j+l}(y))=w\}}+O_l(1).
\]
For the empty word the sum is $J_y(e^T)$. The estimate uses the strict record convention also if $q_0=q_1$. Each $F_w$ admits upper and lower bounded continuous envelopes with arbitrarily small integral difference, for instance by sup- and inf-convolution with multiples of a compatible distance. Their limits agree at every continuity point. Thus the exponential flow estimate applies to these averages.

The Haar means are $\lambda\gamma([w])$, with $\lambda=12\log2/\pi^2$ and $\gamma([\emptyset])=1$. One direct verification is to choose a Lebesgue-typical $y$ with both Gauss frequencies and the denominator exponent $\lambda^{-1}$, and with $a_t b_y$ Haar generic. The last property holds almost everywhere by thickening in the contracting shear and the flow direction. Indeed $L_v a_s U_{-y}$ is a local product chart, Haar almost every point is generic by diagonal ergodicity, and contraction of $L_v$ and a fixed time shift preserve genericity. Diagonal ergodicity follows since an invariant $L^2$ vector is fixed by both shears by contracting them in opposite time directions. The Gauss exponent follows by integration as recalled in Section~\ref{sec:full}. Use the displayed integral on this one typical ray.

Taking $T=N/\lambda$ makes the crossing count differ from $N$ by less than any specified positive multiple of $N$ off an exponentially small event. Changing the endpoint of the sum costs at most this difference. Taking also $T=(1/\lambda\pm\eta)N$ for small $\eta>0$ bounds the $N$th denominator on both sides. Finally choose a finite family of length-$l$ words carrying all but $\eps/4$ of the Gauss mass. Apply the estimates with sufficiently small tolerances there, and bound the omitted mass by normalization. A finite union proves the assertion.
\end{proof}

\section{Consequences for full normality}\label{sec:full}

Let $J$ be an open interval where a $C^3$ diffeomorphism $f$ does not agree identically with a rational fractional-linear map. We may reflect the output to make $f$ increasing. If $Sf=0$ throughout $J$, the derivative identity of Lemma~\ref{jet} makes $H_f$ constant, so $f$ is a real fractional-linear map. The constant inverse matrix is then projectively irrational. Otherwise there is a smaller interval where $Sf$ is nonzero. On a further interval one entry of $H_f$ is strictly monotone. In either case the projectively rational jets occur at most countably often on the selected interval. The same argument applies to the inverse function on an image interval, either by the Schwarzian chain rule or by inversion of the jets.

Every open interval contains a continued-fraction cylinder with its closure in that interval, after an integer translation if needed. We can choose its inverse branch $P$ of even word length, including that translation, so that $P$ is increasing and integral unimodular. On this cylinder the points $P(y)$ for $y\in F_M$ have bounded digits. For $g=f\circ P$ the jet is $P^{-1}H_f(P(y))$ by uniqueness of the osculating map. Thus the exceptional jet set is still countable. Theorem~\ref{flow} gives normal images for almost every such $y$ with respect to the natural measure. Applying the same construction to $f^{-1}$ gives normal inputs with bounded-digit images in the required subinterval. All changes of variable are locally bi-Lipschitz. These sets have dimension at least $\HH F_M$.

For completeness $\HH F_M\to1$. Fix $s<1$ positive. At a large even length $l$ the full collection of cylinders has total length one and exponentially small maximum length, so the sum of their lengths to power $s$ tends to infinity. Choose $l$ and a finite subcollection for which the sum of the $s$th powers of the infimum derivatives exceeds one, by distortion. Their limit set lies in some $F_M$ and has dimension at least $s$ by the pressure argument in Section~\ref{reg}. This proves the claimed full dimension. Bounded digits preclude simple normality, since every digit has positive Gauss probability. Together with Vandehey's result this proves the full-normality part of Theorem~\ref{class} and also rules out all nonrational maps in the finite-order part.

In the real fractional-linear Bernoulli special case, the virtual containment obstruction of \cite[Theorem 9.6]{SW} can be read directly. Conjugating two independent hyperbolic generators into the modular group after taking powers forces a rational conjugating matrix projectively, by the intertwining equations in Section~\ref{station}. The passage from the unit tangent formulation to the oriented lattice space causes no extra obstruction. In dimension two the omitted stabilizer is finite. Any weak limit of lifted averages projecting to Haar is dominated by a fixed multiple of Haar by averaging over that finite group, and flow ergodicity gives equality. Thus the irrational fractional-linear Bernoulli examples alone do not require the future-dependent argument.

\section{A simultaneous construction at every fixed finite order}\label{finite}

Fix $r<\infty$ throughout this section. We give details of the digit switches and the sizes of the families to prove Theorem~\ref{sim}. The observation behind the construction is that switching the phase of a two-cycle costs no input word frequency in the periodic average, but can change the number of output ones.

\subsection{Exact words and free choices}

Write $B=\diag(m,1)$, $m\ge2$ an integer. A word with first digit $m+1$ can be completed by a bounded suffix, depending only on its matrix modulo $m$, to have product $P\equiv I\bmod m$. Indeed the digit generators are invertible modulo $m$ and form a group under positive products there. This group contains the reductions of all integral unimodular matrices since the digit generators, using $T_m\equiv T_0$, generate the interchange and the elementary integer shears modulo $m$. Use fixed representatives of the finitely many residues.

For such a completed word of length at least two,
\[
 BPB^{-1}=
 \begin{pmatrix}p_-&mp\\q_-/m&q\end{pmatrix}
\]
is again the product of a positive digit word. Indeed $0<mp<q$ and $0<q_-/m<q$. The two expansions of $mp/q$ have opposite determinant signs, and the previous denominator in $(0,q)$ is uniquely determined by the sign via the determinant equation. The product identity ensures exact concatenation. Also for all positive integers $b_1,b_2$,
\begin{equation}\label{switch}
      B T_{mb_1}T_{mb_2}B^{-1}=T_{b_1}T_{m^2 b_2}.
\end{equation}
Thus the input pair $(m,2m)$ becomes $(1,2m^2)$ and $(2m,m)$ becomes $(2,m^2)$. The first output has one occurrence of digit one and the second has none.

Put $L=\pi^2/(6\log 2)$. For every fixed $m$ and sufficiently large $j$ there are at least $\exp(Lj-o(j))$ completed words with distinct length-$j$ prefixes, input length $j+O_m(1)$ and output length $j+o(j)$. On both sides all fixed word frequencies converge uniformly to the Gauss values and the logarithm of the denominator is $Lj/2+o(j)$. Here and below uniformity for frequencies refers to any fixed finite list.

To verify this choose a positive Lebesgue measure set of points $z$ with first digit $m+1$ on which both $z$ and $mz$ are uniformly typical for each fixed statistic and $\log q_n/n\to L/2$ uniformly for both. This follows by Gauss ergodicity and Egorov with summable discarded measures. The denominator exponent follows from $|\log q_n-\sum_{i<n}-\log G_0^i z|\le\log2$ for the Gauss map $G_0$, and $\int-\log z\,d\gamma=L/2$. Counting intersected length-$j$ cylinders proves the cardinality bound. Complete each chosen prefix as above. The rational $mp/q$ is within $m/q_j(z)^2$ of $mz$. The distance from $mz$ to either endpoint of its length-$k$ cylinder is at least $1/(4q_{k+2}(mz)^2)$ by the strictly interior closed cylinder two levels deeper and rational separation. Choose $k=j-o(j)$ with $q_{k+2}(mz)/q_j(z)\to0$ uniformly by taking $j-k$ to dominate the uniform logarithmic errors. The output therefore shares the first $k$ digits, and the remaining number is $o(j)$ by Fibonacci growth. This proves the assertions.

\subsection{Compensating the prescribed periodic digits}

Let $\pi$ be the Gauss law of length-$r$ words and $\sigma_m$ the length-$r$ law on the two equally weighted phases of the alternating cycle $(m,2m)$. Choose $0<\theta_m<1/2$ sufficiently small that
\[
                  \rho_m=\frac{\pi-\theta_m\sigma_m}{1-\theta_m}
\]
is strictly positive on every word. Only two inequalities need be checked. The prefix and suffix marginals agree. Thus it is the $r$-word law of a stationary ergodic order-$(r-1)$ Markov source. For $r>1$ take the overlap transition from each $(r-1)$-word with probabilities given by the corresponding ratios. All allowed extensions have positive probability, the countable chain is irreducible, and the displayed marginal gives a stationary probability. For $r=1$ use independent digits. The one-digit expectation of $\log(1+a)$ is bounded by twice the Gauss expectation, uniformly in $m$.

Fix a small $\xi>0$. Form a unit beginning with one freely chosen completed word as above, followed by a fixed completed word of length $(1-\theta_m)\xi j+o(j)$ typical for $\rho_m$. For the latter, prepend $m+1$ to a typical prefix and use the bounded completion. Choose it also typical for $\log(1+a)$. End the unit with $s_j=\lfloor\theta_m\xi j/2\rfloor$ copies of either one of the pairs in \eqref{switch}. We call these two choices the two phases. The length of an input unit is $(1+\xi)j+o(j)$. In either phase its frequencies through length $r$ tend to the required Gauss frequencies by the definition of $\rho_m$. Only $O(r)$ starts are affected by the joins. Since $q(w)\le\prod_{a\in w}(1+a)$ and the logarithmic cost of the weighted periodic part is bounded by the Gauss expectation, one has
\begin{equation}\label{growth}
        2\log q(\text{unit})\le (L+C\xi+o(1))j
\end{equation}
with an absolute $C$, by increasing $j$ as necessary for each fixed $m$. Here the continuant of a concatenation lies between the product of the continuants and twice that product.

The fixed completed part has one common output in both phases. Denote its length by $l_j$ and its number of ones by $v_j$. Its unchanged denominator and Fibonacci growth give $l_j=O(\xi j)+o(j)$. The length and digit-one count of an output unit are consequently
\[
 j+l_j+2s_j+o(j),\qquad
 p j+v_j+\begin{cases}s_j&\text{first phase},\\0&\text{second phase}\end{cases}
             +o(j),\qquad p=\frac{\log(4/3)}{\log2}.
\]
The two resulting ratios differ by an amount bounded below by a positive constant for each fixed $m,\xi$ and large $j$, uniformly in the free choices.

\subsection{One construction for every rational nonunit}

List all $A\in\PGL_2(\Q)\setminus\PGL_2(\Z)$ in a sequence visiting each infinitely often. By Smith normal form of a primitive representative, write $A=U B V$ projectively with $U,V$ integral unimodular and $m\ge2$. Begin with a fixed cylinder in the desired interval, including the integer translation. At the start of a stage targeting $A$, if the product so far is $P$, append a bounded connector $C_0$ ensuring $VPC_0\equiv I\bmod m$. This is possible by the group argument above. If $z$ denotes the remaining tail as a number in $(0,1)$, then
\[
             Ax=U(BVPC_0B^{-1})(mz).
\]
The outside matrix is integral unimodular. Its action changes a bounded initial part of a continued fraction up to a shift. More quantitatively, a matrix of norm $H$ changes at most $O(1+\log(2+H))$ initial positions on either side. Indeed the Euclidean algorithm on its first column represents it by that many inversions and integer translations, with a final triangular unimodular factor. Each such operation and reflection changes at most a constant number of starting digits, independently of the size of the translation. For reflection use $1-[0;a,b,\ldots]=[0;1,a-1,b,\ldots]$ for $a>1$ and $[0;b+1,\ldots]$ for $a=1$. Thus the output offsets at this stage are bounded in terms of the preceding finite levels, uniformly over their finitely many choices.

In the stage use a long run of first-phase units, followed by a much longer run of second-phase units with the same $j$ and same fixed part. Products of the conjugate digit matrices give the exact output prefixes of $mz$. At either endpoint the remaining tail multiplied by $m$ must lie in $(0,1)$ to use these as literal prefixes. At the second endpoint append a single digit $m+1$ before the next connector, and start every unit with $m+1$. This ensures the condition at both endpoints. Endpoint counts for $Ax$ differ from those of the corresponding output runs only by the preceding offsets and, at the second endpoint, the first run.

Here are explicit growth conventions. At stage $s$ choose the unit parameter $j_s$ in advance so that the first $s$ tests in an enumeration of all input words of lengths up to $r$, the output length and digit-one estimates, the logarithmic bounds and the free cardinality estimate have normalized errors at most $1/s$. Make $j_s$ tend to infinity and absorb all fixed costs of the stage, including the connector bound and the logarithmic cost of its entries, into at most $j_s/s$. Choose the first run long enough to dominate the preceding accumulated length and possible output offsets by a factor at least $s$. Choose the second to dominate the first by at least $s$ and to make the cumulative sum of the $j$'s over all units through stage $s$ at least $s j_{s+1}$. These choices are deterministic and possible because the unit parameters were fixed first.

An incomplete unit therefore has negligible relative length. The input belongs to $\mathcal N_r$ by weighted averaging, including at intermediate prefixes. Along the infinitely many stages with any one target $A$ the two endpoint ratios differ by a fixed positive amount for all sufficiently late visits. This proves divergence for every target.

Finally put independent uniform mass on the free choices. At a common level counted in units write $S$ for the sum of their parameters $j$. The cylinders have disjoint interiors because the free words have distinct length-$j$ prefixes at each branching. Their masses are at most $\exp(-(L-o(1))S)$ and lengths at least $\exp(-(L+C\xi+o(1))S)$ by \eqref{growth}. Consecutive $S$ values have ratio tending to one. For any $\epsilon>0$ choose the last level at which $\exp(-(L+C\xi+\epsilon)S)$ exceeds a given small ball radius. The ball meets at most four such cylinders. The mass distribution bound, then $\epsilon\downarrow0$, gives dimension at least $L/(L+C\xi)$. Let $\xi\downarrow0$. This proves Theorem~\ref{sim}. Integral unimodular transformations preserve all the stated frequencies by the tail identities, completing Theorem~\ref{class}.

\section{A nonlinear preserver with Lipschitz second derivative}\label{sec:boundary}

We prove Theorem~\ref{boundary}. Choose a compact positive Lebesgue measure set $K_0\subset(0,1)$ of continued-fraction normal numbers, replacing it by the support of restricted Lebesgue measure. This is possible by Gauss ergodicity and inner regularity. It has empty interior since it contains no rational. Set $A(t)=U_t E U_{-t}$ as in Lemma~\ref{jet}. For a small real $h\in L^\infty[0,1]$ supported on $K_0$, solve
\[
             H'=h(t) A(t)H,\qquad H(0)=I.
\]
The solution is absolutely continuous, has determinant one, and is uniformly close to $I$ for small norm by the integral equation. We will arrange $H(1)=I$. Define $g(t)=H(t)^{-1}\cdot t$ on the interval and extend by the identity. All denominators stay nonzero. The infinitesimal projective field of $A(t)$ at a variable $y$ is $-(y-t)^2$. It and its first derivative vanish at $t$. Consequently for $k=1,2$,
\begin{equation}\label{oscul}
            g^{(k)}(t)=
              \left.\partial_y^k(H(t)^{-1}\cdot y)\right|_{y=t}.
\end{equation}
In fact the first identity holds almost everywhere by the chain rule, since the matrix-variation term is the field multiplied by a smooth derivative. Its right side is Lipschitz, giving the identity everywhere. Differentiate again almost everywhere. The derivative of the field also vanishes there, and the same reasoning proves the second identity with a Lipschitz right side. Hence $g$ is $C^{2,1}$, with positive derivative bounded away from zero. The same holds for $g^{-1}$. These identities show that $H(t)^{-1}$ is the projective second-order jet of $g$.

\begin{lem}[Local control]\label{control}
At any such small control, the endpoint matrix on a subinterval $[a,b]$ can be varied in an open neighborhood by arbitrarily small perturbations supported on any specified positive-measure subset of $K_0\cap(a,b)$, with the initial matrix fixed. The size of the neighborhood may depend on the allowed perturbation.
\end{lem}
\begin{proof}
Differentiation of the integral equation in a bounded direction $v$ gives the left-trivialized endpoint derivative
\[
     H(b)^{-1}\partial_v H(b)=
                 \int_a^b v(t) H(t)^{-1} A(t) H(t)\dd t .
\]
This follows also from the uniformly convergent iterated integral series on bounded sets of controls. The integrand after omitting $v$ is a nonzero scalar multiple of $A(g(t))$. Indeed both are rank-one nilpotents with kernel and image the projective line represented by $(g(t),1)^{\mathsf T}$. The matrices $A(y)=\left(\begin{smallmatrix}y&-y^2\\1&-y\end{smallmatrix}\right)$ for three distinct $y$ span $\mathfrak{sl}_2$ by the Vandermonde determinant. Take three distinct density points of the allowed subset and normalized indicators of small disjoint neighborhoods intersected with it. Their integrals remain independent by continuity and strict monotonicity of $g$. Apply the finite-dimensional inverse function theorem on these three directions.
\end{proof}

First arrange $H(1)=I$ with a nonzero arbitrarily small control. Start at zero, reserve a positive-measure part of $K_0$ for a small nonzero multiple of its indicator, and correct the endpoint on a disjoint positive-measure part by Lemma~\ref{control} and the implicit function theorem. Fix such a control $h_0$. Maintain a total budget of further changes less than $\|h_0\|_\infty/2$ and small enough for all denominator bounds.

Enumerate the bounded complementary intervals of $K_0$ between its extrema. In each new gap aim to make the constant value of $H$ a matrix in $\SL_2(\Q)$, a dense subgroup of $\SL_2(\R)$ by the determinant chart. Preserve the values on all earlier gaps and at zero and one. Between the nearest previously fixed gap or endpoint on the left and the new gap there is a positive-measure part of $K_0$, and likewise on the right, by the support property and absence of isolated points. Use Lemma~\ref{control} on the left to attain a nearby rational matrix on the new gap and on the right to restore the previous endpoint value exactly. More explicitly the six-parameter derivative for the two successive target values is block triangular with invertible diagonal blocks. The rational target may be chosen so close that the total change at step $j$ is below $2^{-j}$ times the remaining initial budget. No change propagates beyond the restored endpoint.

The controls converge in $L^\infty$ to a nonzero small $h$. Solutions converge uniformly by the integral equation, so all imposed values persist. Thus $g$ is rational fractional-linear on every complementary interval and is the identity on the exterior. If $g$ were the identity everywhere, \eqref{oscul} would force $H$ projectively constant, hence $h=0$ almost everywhere, a contradiction. In particular it cannot be one global fractional-linear map.

Finally take $f=g^{-1}$. If $x\in\mathcal N_\infty$ and $y=f(x)$ belongs to $K_0$, then $y$ is normal by construction. Otherwise $x=g(y)$ on a rational projective branch and the inverse branch preserves normality by \cite{Van}. This proves Theorem~\ref{boundary}. The direction of inversion matters. We do not assert that this example preserves every finite order of normality.

\section*{Scope of the results}
The maps in Theorem~\ref{class} are local diffeomorphisms on intervals. The finite-order constructions may depend on $r$. Vandehey's theorem rules out a common witness for every $r$. For Corollary~\ref{translate} the exceptional null set may depend on the irrational translation. In the analytic deviation estimate the constants depend on the maps, the source, the test and the tolerance. There is no uniform rate as a map approaches a rational relation.

\end{document}